\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{hyperref}
\hypersetup{pdftitle={Butson Hadamard matrices of order 8q from finite fields},pdfauthor={Alexander Kolpakov},
 colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newcommand{\F}{\mathbb F}
\newcommand{\BH}{\mathrm{BH}}
\newcommand{\GH}{\mathrm{GH}}
\title{Butson Hadamard matrices of order \(8q\) from finite fields}
\author{Alexander Kolpakov}
\date{9 December 2026}
\begin{document}
\maketitle

\begin{abstract}
For every odd prime power \(q=p^e\ge7\), we construct a Butson Hadamard
matrix of order \(8q\) with entries among the \(p\)th roots of unity.
Its entries come from a generalized Hadamard array over \(\F_q\)
in which each field element occurs eight times in every difference
of distinct rows. For \(q\ge9\), four nonzero squares supply the
column directions for a construction using three Walsh transforms.
At \(q=7\) a single array on the affine group of \(\F_8\) gives two
monomially inequivalent seven-phase matrices of order 56, exchanged
by complex conjugation. These constructions settle four of the five
cases in Nuñez Ponasso's Research Problem~9.
The case \(\BH(40,5)\) remains open to the author's knowledge.
\end{abstract}

\section{From field elements to roots of unity}

Can one write 56 mutually orthogonal rows of length 56 using only
seventh roots of unity? Write each entry as \(\zeta^x\), where
\(\zeta=\exp(2\pi i/7)\) and \(x\in\F_7\). The inner product of two
rows is the sum of the roots whose exponents are their differences.
If the differences contain each residue eight times, that sum is
\(8(1+\zeta+\cdots+\zeta^6)=0\). We shall construct such an exponent
array. Replacing \(\zeta\) by \(\zeta^{-1}\) in the same array gives a
second matrix, and at order 56 the two are monomially inequivalent.

A Butson Hadamard matrix in \(\BH(n,p)\) is an \(n\)-by-\(n\) matrix
\(H\) of \(p\)th roots of unity satisfying \(HH^*=nI\). For \(p=2\)
its entries are real signs. Two matrices are \emph{monomially
equivalent} if one can be obtained from the other by independent row
and column permutations and by multiplying rows and columns by scalars
of modulus one.

\begin{theorem}\label{thm:index-eight}
For every odd prime power \(q=p^e\ge7\), there exists a Butson Hadamard
matrix in \(\BH(8q,p)\). More precisely, there is an \(8q\)-by-\(8q\)
array over \(\F_q\) in which every difference of distinct rows contains
each field element eight times. Applying any nontrivial additive character
to its entries gives a matrix in \(\BH(8q,p)\).
At \(q=7\) there are at least two monomial equivalence classes,
represented by a matrix and its complex conjugate.
\end{theorem}

De Launey and Dawson proved existence at every prime \(p>19\).
They also treated extension fields and showed that their two proposed
forms have no solution at \(q=17,19,27\)
\cite[Theorem~1.2 and \S4]{deLauneyDawson}.
Nuñez Ponasso's Research Problem~9 asks for the primes \(5,7,11,13,17\)
\cite[p.~104]{NP}. The theorem gives orders \(56,88,104,136\) for the
last four. Lampio's earlier table also records the order-56 question
for seventh roots \cite[Table~3.1]{Lampio}.

\subsection{What a character tells us about two rows}

Let \(K=\F_q\) with \(q=p^e\), and write \(n=\lambda q\). A generalized
Hadamard matrix over the additive group of \(K\) is an \(n\)-by-\(n\)
array \(E\) in which each element of \(K\) occurs exactly \(\lambda\)
times in the entrywise difference of any two distinct rows. The
multiplicity \(\lambda\) is its \emph{index}. In the notation of de
Launey and Dawson the array belongs to \(\GH(n;(K,+))\).

An additive character is a map \(\psi\) from \(K\) to the unit circle
with \(\psi(x+y)=\psi(x)\psi(y)\). It takes values among the \(p\)th
roots because \(\psi(x)^p=\psi(px)=1\). A nontrivial character takes
all \(p\) values, each on \(q/p\) field elements. Write \(\psi(E)\)
for the complex matrix obtained by applying \(\psi\) to each entry.
Schmidt gives the character criterion for any finite abelian group
\cite[Proposition~2.5 and Corollary~2.6 in the author's version]{Schmidt}.
We give the proof for the additive group of \(K\).

\begin{proposition}\label{prop:characters}
An array \(E\) over \(K\) belongs to \(\GH(n;(K,+))\) if and only if
\(\psi(E)\) belongs to \(\BH(n,p)\) for every nontrivial additive
character \(\psi\) of \(K\). If \(K=\F_p\), one nontrivial character
suffices.
\end{proposition}

\begin{proof}
Fix two distinct rows of \(E\), and let \(N_z\) count the columns
where their difference is \(z\). Their inner product after applying
\(\psi\) is
\[
              \sum_{z\in K}N_z\psi(z).
\]
If every \(N_z=\lambda\), each \(p\)th root occurs
\(\lambda q/p=n/p\) times among the quotients of the two rows
for every nontrivial \(\psi\). Their sum therefore vanishes.
Each row has squared norm \(n\).

Conversely, suppose all these inner products vanish. The trivial
character gives the sum \(\sum_z N_z=n\). Choose an \(\F_p\)-basis
of \(K\) and put \(\zeta_p=\exp(2\pi i/p)\). The \(q\) additive
characters in these coordinates are \(\psi_a(z)=\zeta_p^{a\cdot z}\)
for \(a\in\F_p^e\). Summing the geometric series in each coordinate
gives \(\sum_a\psi_a(z-w)=q\) for \(z=w\) and zero otherwise.
Consequently, for each \(w\in K\),
\[
 qN_w=\sum_a\psi_a(-w)\sum_z N_z\psi_a(z)=n .
\]
This recovers \(N_w=\lambda\) separately for every field element.

Over \(\F_p\), fix any nontrivial character and put
\(\xi=\psi(1)\), a primitive \(p\)th root of unity. A vanishing inner
product says that the polynomial \(\sum_{j=0}^{p-1}N_jX^j\) vanishes
at \(\xi\). Its degree is at most \(p-1\), so it is a multiple by a
constant of the minimal polynomial \(1+X+\cdots+X^{p-1}\)
(irreducible by Eisenstein after \(X\mapsto X+1\)). Its coefficients
are therefore equal.
\end{proof}

Thus, after fixing a primitive \(p\)th root, taking the exponents of a
\(\BH(n,p)\) recovers a generalized Hadamard array over \(\F_p\) of
index \(n/p\). When we use a larger field to construct the exponents,
a single character combines several field elements into each phase.
For example, at \(q=9\) write a field element as
\(a+bT\), with \(a,b\in\F_3\) and \(T^2=-1\). The character
\(a+bT\mapsto\exp(2\pi i a/3)\) sees only \(a\). For rows of length
72, orthogonality under this one character forces 24 differences for
each value of \(a\), by the same minimal-polynomial argument. Our
array has eight for each of the nine pairs \((a,b)\). Testing it
under all characters recovers those nine counts. At \(q=3\) the
prime-field case of Proposition~\ref{prop:characters} applies to the
known \(\BH(24,3)\) \cite[Theorem~4.3.4]{NP}, so among odd field
sizes only \(q=5\) remains open to the author's knowledge.

\subsection{Choosing the field array}

One way to build a matrix of order \(8q\) is to choose eight row
labels and eight disjoint column labels in \(\F_q\) on which the
quadratic characters of their differences form a real Hadamard
matrix \cite{deLauneyDawson,Sz}. This requires sixteen distinct
labels, already too many at \(q=7,9,11,13\). For \(q\ge9\) we use
only four row directions and four column directions on the projective
line. Three Walsh transforms turn their sign pattern into an array
with eight blocks in each direction. We first derive its entries
and then show that any four distinct nonzero squares can serve as the
columns. At \(q=7\) the required pattern of four columns is impossible.
There we use the multiplication table of the 56 affine maps of
\(\F_8\) to construct the exponents directly.

\section{Three Walsh transforms over an odd field}\label{sec:walsh}

Let \(K=\F_q\) have odd characteristic \(p\). We construct an array
\(E\) of field elements by first building a unitary matrix whose
entries all have the same absolute value. After a common rescaling,
its entries will be the phases \(\psi(E_{ij})\). We do this for
every nontrivial additive character \(\psi\) using the same \(E\).
This last point lets us recover the multiplicity of each field
element in a row difference.

Write a row label as \((i,x)\) and a column label as \((j,y)\), where
\(i,j\in\{0,1\}^3\) and \(x,y\in K\). The three bits give us eight
blocks in each direction. We mix one bit at a time with the matrix
\[
 W=\frac{1}{\sqrt2}\begin{pmatrix}1&1\\1&-1\end{pmatrix}.
\]
Between two successive changes of bit, we can act on the field
coordinate by a unitary operator which depends on the three bits
then visible. We label these operators by the \(2\)-by-\(2\)
matrices of determinant one over \(K\), the group \(\mathrm{SL}_2(K)\).
The operators form its Weil representation. We need their phases
as well as their absolute values because for odd \(p\) a stray
minus sign takes an entry outside the \(p\)th roots of unity.

\subsection{The field operators}

Fix a nontrivial additive character \(\psi\) of \(K\). The quadratic
character \(\chi\) is \(1\) on nonzero squares, \(-1\) on nonsquares
and \(0\) at zero. Put
\[
 \gamma_\psi=q^{-1/2}\sum_{z\in K}\psi(z^2/2).
\]
Each \(t\in K\) has \(1+\chi(t)\) square roots. Summing first over
\(t=z^2\) and then replacing \(ut\) by \(t\) gives
\(\sum_z\psi(uz^2/2)=\sqrt q\,\gamma_\psi\chi(u)\) for \(u\ne0\).
Here the constant part of \(1+\chi(t)\) contributes zero because
a nontrivial additive character sums to zero over \(K\).
The squared modulus of the sum for \(u=1\) is
\(\sum_{z,w}\psi((z-w)(z+w)/2)=q\). Indeed the two factors
\(z-w,z+w\) are independent coordinates, and summing over the second
gives zero unless the first is zero. Conjugating the sum takes \(u=1\)
to \(u=-1\), so \(\gamma_\psi^2=\chi(-1)\).

For \(g=\left(\begin{smallmatrix}\alpha&\beta\\\kappa&\delta\end{smallmatrix}\right)
\in\mathrm{SL}_2(K)\), use the following operator in the coordinate
basis indexed by \(K\).
\begin{equation}\label{eq:field-kernel}
 \rho_\psi(g)_{x,y}=
 \begin{cases}
 \displaystyle
 \frac{\chi(\beta)}{\sqrt q\,\gamma_\psi}
 \psi\!\left(\frac{\delta x^2-2xy+\alpha y^2}{2\beta}\right),
       &\beta\ne0,\\[6pt]
 \displaystyle
 \chi(\alpha)\psi\!\left(\frac{\kappa x^2}{2\alpha}\right)
 \mathbf 1_{\{y=x/\alpha\}},&\beta=0 .
 \end{cases}
\end{equation}
When \(\beta\ne0\), the term \(\psi(-xy/\beta)/\sqrt q\) is a Fourier
matrix with its columns permuted. The other factors multiply rows or
columns by scalars of modulus one. When \(\beta=0\), there is one
unit-modulus entry in each row and column. Both operators are unitary.
For the relation between the Fourier normalization and the Weil
representation, see \cite{WeilRep}.

Appendix~\ref{app:kernel} verifies the multiplication law
\(\rho_\psi(g)\rho_\psi(h)=\rho_\psi(gh)\), including the phase in
\eqref{eq:field-kernel}. This lets us multiply two-by-two matrices
when we follow an entry through the construction.

\subsection{Reading a block from its two bit labels}

Write \(i=(a,b,c)\) and \(j=(l,s,t)\). Choose four lists of eight
matrices in \(\mathrm{SL}_2(K)\), denoted by \(A,B,C,D\) with
three-bit subscripts. For fixed input \(j\) and output \(i\) there
is just one sequence of intermediate bit labels. The first Walsh
transform changes only the first bit, the second changes only the
second, and the third changes only the third. The labels follow the path
\[
 (l,s,t)\ \xrightarrow{\,W_1\,}\ (a,s,t)\
 \xrightarrow{\,W_2\,}\ (a,b,t)\
 \xrightarrow{\,W_3\,}\ (a,b,c).
\]
At each of these four labels we also act on the field coordinate.
In the order shown the operators are \(\rho_\psi(D_{lst})\),
\(\rho_\psi(C_{ast})\), \(\rho_\psi(B_{abt})\) and
\(\rho_\psi(A_{abc})\). At each stage they form a block diagonal
unitary matrix, so the product of all seven operations is unitary.
Since \(W_{u,v}=(-1)^{uv}/\sqrt 2\), the
block in position \((i,j)\) of this unitary matrix is
\begin{equation}\label{eq:eight-path}
 2^{-3/2}(-1)^{al+bs+ct}\rho_\psi(g_{ij}),\qquad
 g_{ij}=A_{abc}B_{abt}C_{ast}D_{lst}.
\end{equation}
If the quadratic character in \eqref{eq:field-kernel} supplies the
same sign, the two signs cancel in every entry of this block.

\begin{proposition}\label{prop:walsh-kernel}
Suppose that \(\chi((g_{ij})_{12})=(-1)^{al+bs+ct}\) for all \(i,j\).
Writing \((\alpha_{ij},\beta_{ij})\) for the first row of \(g_{ij}\)
and \(\delta_{ij}\) for its bottom-right entry, put
\begin{equation}\label{eq:eight-exponent}
 E_{(i,x),(j,y)}
   =\frac{\delta_{ij}x^2-2xy+\alpha_{ij}y^2}{2\beta_{ij}} .
\end{equation}
Each element of \(K\) occurs eight times in the difference of every
pair of distinct rows of \(E\). Applying a nontrivial additive
character to its entries gives a \(\BH(8q,p)\).
\end{proposition}
\begin{proof}
The sign condition makes every \(\beta_{ij}\) nonzero. Multiply
\eqref{eq:eight-path} by \(\gamma_\psi\sqrt{8q}\) and use the first
line of \eqref{eq:field-kernel}. Its entries become
\(\psi(E_{(i,x),(j,y)})\), so the resulting Gram matrix is \(8qI\).
The additive group of \(K\) has exponent \(p\), hence these entries
are \(p\)th roots of unity.

The matrices \(g_{ij}\) and the exponents in \eqref{eq:eight-exponent}
are the same for every \(\psi\). Thus the calculation gives a Butson
Hadamard matrix for every nontrivial character of \(K\).
Proposition~\ref{prop:characters} now gives eight occurrences of each
field element in every row difference.
\end{proof}

\section{Choosing the four lists of field matrices}\label{sec:field-sizes}

For vectors \(r=(r_1,r_2),z=(z_1,z_2)\) in \(K^2\), write
\([r,z]=r_1z_2-r_2z_1\). A point of the projective line is a nonzero
vector up to multiplication by a nonzero scalar. Choose eight
distinct projective points, four row directions \(r_{bc}\)
and four column directions \(z_{sl}\), with
\(b,c,s,l\in\{0,1\}\). We use the same letters for chosen vector
representatives. Our local requirement is that signs \(R_{bc},S_{sl}\)
can be chosen so that
\begin{equation}\label{eq:eight-local}
 R_{bc}S_{sl}\chi([r_{bc},z_{sl}])=(-1)^{bs}.
\end{equation}
Thus the four rows come in pairs indexed by \(b\) and the four
columns in pairs indexed by \(s\). The cross signs are positive
except where the second pair of rows meets the second pair of columns.

\subsection{Four square columns}

Represent a finite point \(x\) of the projective line by \((x,1)\)
and the point at infinity by \((1,0)\). Against a column \(x\), a finite row \(u\)
has determinant \(u-x\), and the row \(\infty\) has determinant one.
We need two rows of constant sign on four columns. We also need two
further rows that divide the columns into the same two pairs, up to
reversing all the signs in a row.

\begin{lemma}\label{lem:four-squares}
In every odd field \(K\) of size \(q\ge9\), \emph{any} four distinct
nonzero squares can serve as the column directions in
\eqref{eq:eight-local}.
\end{lemma}
\begin{proof}
Let \(T\) consist of four nonzero squares. The rows \(\infty\) and
\(0\) already have constant signs on \(T\), namely \(1\) and
\(\chi(-1)\). For a finite row \(u\) write
\[
                 S(u)=\sum_{x\in T}\chi(u-x).
\]
A row outside \(T\) has two signs of each kind exactly when \(S(u)=0\).
To count how many such rows there must be, expand \(\sum_u S(u)^2\).
For distinct \(x,y\),
\begin{equation}\label{eq:quadratic-correlation}
 \sum_{u\in K}\chi((u-x)(u-y))=-1 .
\end{equation}
Indeed \(u\mapsto(u-x)/(u-y)\) carries \(K\setminus\{y\}\)
bijectively onto \(K\setminus\{1\}\), and \((u-y)^2\) is a nonzero
square there. For \(x=y\) the sum is \(q-1\). The four diagonal terms
and twelve ordered off-diagonal terms therefore give
\[
             \sum_{u\in K} S(u)^2=4(q-1)-12=4(q-4).
\]
At the four points of \(T\), the sum \(S(u)\) has three terms equal
to signs and one zero, so each of these points contributes at least
one. Among the other \(q-4\) rows, let \(B\) count those with two
signs of each kind and \(C\) those with all four signs equal. The
remaining rows have \(S(u)=\pm2\). Hence
\[
        4(q-4)\ \ge\ 4+16C+4(q-4-B-C),
        \qquad B\ge 3C+1 .
\]
Row \(0\) is constant, so \(C\ge1\) and \(B\ge4\). There are only
three ways to divide four columns into two unordered pairs. Two of
these \(B\) rows must give the same division. Call them \(u,v\).
Order the columns by their pairs and change the signs of rows as
needed. The four rows \(\infty,0,u,v\) now have the pattern
\[
 \begin{pmatrix}
 +&+&+&+\\ +&+&+&+\\ +&+&-&-\\ +&+&-&-
 \end{pmatrix},
\]
where \(+\) and \(-\) denote \(1\) and \(-1\). This is
\eqref{eq:eight-local}. The required four squares exist because
\((q-1)/2\ge4\).
\end{proof}

For example, take \(K=\F_{11}\) and \(T=\{1,3,4,5\}\). In this
column order the signs on rows \(7\) and \(10\) are
\((-,+,+,-)\) and \((+,-,-,+)\). Both rows split off the pair
\(\{3,4\}\). Use column order \(3,4,1,5\) and multiply rows
\(0\) and \(10\) by \(-1\). With rows \(\infty,0,7,10\) this gives
the displayed pattern.

\subsection{From four directions on each side to eight blocks}

\begin{lemma}\label{lem:local-table}
One configuration satisfying \eqref{eq:eight-local} supplies all
the matrices in Proposition~\ref{prop:walsh-kernel}.
\end{lemma}
\begin{proof}
For fixed \(a,t\), the product in \eqref{eq:eight-path} uses first
rows of \(A_{abc}B_{abt}\) and second columns of \(C_{ast}D_{lst}\).
The matrices \(A_{abc}\) must work at both values of \(t\), and
\(D_{lst}\) at both values of \(a\). Two ordered bases are related
by a determinant-one matrix precisely when their determinants agree.
We shall therefore arrange that each row-pair determinant is
independent of \(t\), and each column-pair determinant independent of
\(a\). In the original table these characters, with the chosen row
and column signs, are
\[
 U_b=R_{b0}R_{b1}\chi([r_{b0},r_{b1}]),\qquad
 V_s=S_{s0}S_{s1}\chi([z_{s0},z_{s1}]).
\]
Make a second table by applying \((x,y)\mapsto(hx,y)\) to all eight
vectors, for a nonsquare \(h\), and negating all four column signs.
The determinant character changes sign for every pair of vectors.
Negating the column signs restores \eqref{eq:eight-local}. In the
formula for \(V_s\) two column signs change together. Thus the new
pair signs are \(-U_b,-V_s\).

Use the first table if \(a=t\) and the second if \(a\ne t\).
The symbols \(r,z,R,S\) in the remainder of the proof refer to the
table chosen for \(a,t\). Scale its row vectors by elements
\(\lambda_{bc}\) of character \(R_{bc}(-1)^{ct}\), and its column
vectors by elements \(\mu_{sl}\) of character \(S_{sl}(-1)^{al}\).
Then
\[
 \chi([\lambda_{bc}r_{bc},\mu_{sl}z_{sl}])=(-1)^{al+bs+ct}.
\]
The determinant of the two scaled rows with a given \(b\) has
character \((-1)^{a+t}U_b(-1)^t=(-1)^aU_b\), independent of \(t\).
The determinant of the two scaled columns with a given \(s\) has
character \((-1)^{a+t}V_s(-1)^a=(-1)^tV_s\), independent of \(a\).

We can now arrange equality of the determinants themselves. Choose
\(k_{ab}\in K^\times\) of character \((-1)^aU_b\) and
\(v_{st}\in K^\times\) of character \((-1)^tV_s\). Multiply the
second member of each scaled row pair by \(k_{ab}\) divided by the
current pair determinant. The quotient is a nonzero square, so
all cross signs are preserved. In the same way fix each column-pair
determinant to \(v_{st}\). Denote the resulting vectors by
\(\widetilde r_{bc}\) and \(\widetilde z_{sl}\).

For fixed \(a,b\) give \(A_{ab0},A_{ab1}\) first rows \((1,0)\)
and \((0,k_{ab})\), respectively, and complete both matrices to
determinant one. There is a determinant-one right action \(B_{abt}\)
taking these first rows to \(\widetilde r_{b0},\widetilde r_{b1}\),
since the two ordered bases have the same determinant \(k_{ab}\).
For fixed \(s,t\), give \(D_{0st},D_{1st}\) second columns
\((1,0)^{\mathsf T},(0,v_{st})^{\mathsf T}\) and complete both to
determinant one. Write \(z^\perp=(z_2,-z_1)^{\mathsf T}\).
The two columns \(\widetilde z_{s0}^\perp,\widetilde z_{s1}^\perp\)
also have determinant \(v_{st}\), because \(z\mapsto z^\perp\)
preserves determinants of pairs. A determinant-one left action
\(C_{ast}\) therefore takes the two chosen input columns to these
columns. The \((1,2)\) entry of \(A_{abc}B_{abt}C_{ast}D_{lst}\)
is now \(\widetilde r_{bc}\widetilde z_{sl}^\perp=
[\widetilde r_{bc},\widetilde z_{sl}]\). Its character is the
required sign for every \(i,j\).
\end{proof}

Lemma~\ref{lem:four-squares} supplies the directions for every odd
\(q\ge9\), and Lemma~\ref{lem:local-table} supplies the matrices in
Proposition~\ref{prop:walsh-kernel}. That proposition gives the
array and hence the Butson Hadamard matrices of
Theorem~\ref{thm:index-eight} for \(q\ge9\).

\paragraph{One entry at order 88.}
Return to the four columns \(3,4,1,5\) over \(\F_{11}\), and follow
the block with \(i=j=(0,1,0)\). The middle Walsh transform contributes
a minus sign. Here \(a=t=0\), so we use the original table. For \(b=1\)
its two row vectors, with the required signs, can be taken as
\((7,1)\) and \(2(10,1)=(9,2)\), of determinant \(5\). For \(s=1\)
the column directions are \((1,1),(5,1)\), of determinant \(7\).
The basis changes in the proof can therefore be made with
\[
 A_{010}=I,\quad B_{010}=\begin{pmatrix}7&1\\4&7\end{pmatrix},
 \quad C_{010}=\begin{pmatrix}1&8\\10&4\end{pmatrix},
 \quad D_{010}=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
The first row of \(B_{010}\) is \((7,1)\), and five times its second
row is \((9,2)\), as required. Multiplying the four matrices gives
\(\bigl(\begin{smallmatrix}6&6\\6&8\end{smallmatrix}\bigr)\).
Its upper-right entry \(6\) is a nonsquare, so its character cancels
the Walsh sign. At the inner coordinates \(x=y=1\), the exponent in
\eqref{eq:eight-exponent} is \((8-2+6)/(2\cdot6)=1\) in \(\F_{11}\).
For the character \(z\mapsto\exp(2\pi i z/11)\), this gives the entry
\(\exp(2\pi i/11)\) in the order-88 matrix.

\paragraph{Why the construction changes at seven.}
The local sign condition \eqref{eq:eight-local} requires the first
two row directions to have the same determinant signs, up to a fixed
factor, on all four column directions. For distinct row directions
\(r_0,r_1\), the ratio
\[
             z\longmapsto \frac{[r_0,z]}{[r_1,z]}
\]
takes each value of \(\F_q^\times\) once as \(z\) ranges over the
projective line with \(r_0,r_1\) removed. Indeed the two determinants
are independent linear coordinates for \(z\). Exactly \((q-1)/2\)
of those ratios have either given quadratic character. At \(q=7\)
there are only three choices of a column with the required sign.
This rules out the four-direction construction at seven. To treat
this field we turn to the affine group of order 56.

\section{A seven-phase matrix on the affine group of order 56}\label{sec:affine}

At $q=7$ we can write the entire matrix using a table of just 56
exponents. The affine line over $\F_8$ has eight translations and
seven nonzero multipliers, so its affine group $G$ has exactly the 56
elements needed to index a row. Write $(a,b)$
for the map $x\mapsto ax+b$, so that $a\ne0$ and
\[
    (a,b)(c,d)=(ac,ad+b).
\]
Use $\F_8=\F_2[X]/(X^3+X+1)$ and label $b_0+b_1X+b_2X^2$ by
$b_0+2b_1+4b_2$. Thus addition of labels is bitwise exclusive-or,
and the successive powers $X^0,\ldots,X^6$ have labels
$1,2,4,3,6,7,5$. The row and column labels in the following table
are elements of $\F_8$. Its entries belong to $\F_7$.
\[
\begin{array}{c|rrrrrrrr}
f(a,b)&b=0&1&2&3&4&5&6&7\\ \hline
a=1&0&0&1&1&4&4&2&2\\
2&2&4&4&2&6&3&3&6\\
3&1&4&1&4&6&5&6&5\\
4&1&2&5&3&2&1&3&5\\
5&4&2&3&6&4&2&3&6\\
6&4&1&5&6&6&5&1&4\\
7&2&1&5&3&5&3&2&1
\end{array}
\]

For example, the group labels $g=(2,1)$ and $h=(4,3)$ give
$gh=(3,7)$. Indeed $2\cdot4$ has label $3$, while $2\cdot3+1$
has label $7$ in $\F_8$. The last entry of line $a=3$ is $5$,
so row $g$, column $h$ of the complex matrix contains $\zeta^5$.

\begin{proposition}\label{prop:affine56}
The matrix $H_{g,h}=\zeta^{f(gh)}$
for $g,h\in G$ belongs to $\BH(56,7)$. In the difference of any two
distinct rows of its exponent matrix, each element of $\F_7$ occurs
eight times.
\end{proposition}

\begin{proof}
The row indexed by the identity reads off the table. Every other row
reads the same table in a different order. To compare rows $g_1$ and
$g_2$, put $k=g_1g_2^{-1}$ and change the column variable to $h'=g_2h$.
Their exponent differences are the 56 values $f(kh')-f(h')$.
For $k=(u,v)$, their multiplicities are therefore
\[
 n_{u,v}(r)=
 \sum_{a\in\F_8^\times}\sum_{b\in\F_8}
 \mathbf{1}\{f(ua,ub+v)-f(a,b)=r\},\qquad r\in\F_7 .
\]
Two symmetries shorten this calculation. The field Frobenius and
conjugation by the translation $x\mapsto x+1$ induce the commuting
automorphisms $S(a,b)=(a^2,b^2)$ and $J(a,b)=(a,b+1+a)$.
The table gives $f(Sg)=4f(g)$ and $f(Jg)=f(g)$. Replacing $k$ by $Sk$
thus permutes the seven multiplicities by $r\mapsto4r$, and replacing
$k$ by $Jk$ preserves all seven. The following table lists one
representative $(u,v)$ per nonidentity orbit. The last column is the
result of the displayed sum for each listed representative.
\[
\begin{array}{c|l|c|c}
 u&v&\text{size of each orbit}&(n_{u,v}(0),\ldots,n_{u,v}(6))\\ \hline
 1&1&1&(8,8,8,8,8,8,8)\\
 1&2,3&3&(8,8,8,8,8,8,8)\\
 2&0,1,4,5&6&(8,8,8,8,8,8,8)\\
 3&0,1,4,5&6&(8,8,8,8,8,8,8)
\end{array}
\]
For example, $k=(1,1)$ exchanges adjacent entries within each line of
the exponent table. The first line contributes eight zeros. The other
six lines together contribute eight of each nonzero residue. The orbit
sizes account for all $1+2\cdot3+8\cdot6=55$ choices of $k\ne1_G$.
Each off-diagonal inner product is $8\sum_{r=0}^{6}\zeta^r=0$, and
each row has squared norm 56.
\end{proof}

The translation case also explains how we found the table. We imposed
the two symmetries $f(Sg)=4f(g)$ and $f(Jg)=f(g)$ and tested the
nonidentity translations first. Translating the output of $x\mapsto
ax+b$ leaves $a$ fixed, so each such test compares entries in the same
line of the table. Only after these counts added to eight at every
residue did we test the maps that compare different lines.

\begin{proposition}\label{prop:affine56-classes}
$H$ and its complex conjugate represent two distinct monomial
equivalence classes in $\BH(56,7)$.
\end{proposition}

\begin{proof}
Every pair of distinct rows gives the same seven difference counts.
To distinguish the two matrices we keep track of two differences
in the \emph{same} column. For an ordered triple of distinct rows,
let $C(a,b)$ be the number of
columns where the second exponent minus the first is $a$ and the third
minus the first is $b$. Permuting columns or multiplying a column by a
phase preserves these counts. Multiplying rows by phases translates the
two arguments of $C$. This remains true for arbitrary unit complex
multipliers. Whenever the new entries are seventh roots, the
ratio of two row multipliers is a seventh root, as one sees by taking
the quotient of the two entries in any one column.
We compare the counts at $(a,b)$ and $(a+s,b)$. The sum of their
products is unchanged when $s$ is reversed. Squaring the first
factor lets the sum distinguish the two directions while preserving
translation invariance. In particular,
\[
 U_s(C)=\sum_{a,b\in\F_7} C(a,b)^2 C(a+s,b)
\]
is invariant for the triple under these operations. Row permutations
preserve the multiset of $U_s$ over all ordered triples. Conjugation
replaces $C(a,b)$ by $C(-a,-b)$, so it interchanges the multisets for
$s=1$ and $s=-1$.

We distinguish them by counting the occurrences of 68. For this count
the first row may be fixed at $1_G$, since the relabelling
$(g,h)\mapsto(gr^{-1},rh)$ preserves the product $gh$ and carries any
chosen first row $r$ to $1_G$. For the remaining ordered rows $u,v$,
the entries of $C$ are given by
\[
C(a,b)=\#\{h\in G: f(uh)-f(h)=a,\quad f(vh)-f(h)=b\}.
\]
Of the $55\cdot54$ pairs $u,v$, the pairs giving $U_1(C)=68$ are
\[
\begin{array}{c|cccc}
 u&(4,0)&(4,5)&(6,3)&(6,4)\\
 v&(7,7)&(7,1)&(4,4)&(4,1)
\end{array}.
\]
None gives $U_{-1}(C)=68$. For the first pair in the table the seven
contributions to $U_1$, summed over $a$ at each successive $b$, are
$8,9,7,12,11,14,7$. They sum to 68. The following loop reproduces
the count, with differences and subscripts taken modulo seven.
\begin{verbatim}
for u,v distinct in G minus the identity, in both orders:
    C = a 7 by 7 array of zeros
    for h in G:
        C[f(u*h)-f(h), f(v*h)-f(h)] += 1
    for s in {1,-1}:
        if sum(C[a,b]^2 * C[a+s,b] for all a,b) == 68:
            record (s,u,v)
\end{verbatim}
Allowing all first rows multiplies both counts by 56, giving 224
occurrences for $H$ and zero for its conjugate. Hence the two matrices
are monomially inequivalent. Allowing Galois conjugation as an
additional operation would identify this pair.
\end{proof}

Propositions~\ref{prop:affine56} and~\ref{prop:affine56-classes}
give the order-56 case and complete the proof of
Theorem~\ref{thm:index-eight}.

\appendix
\section{Multiplication of the field operators}\label{app:kernel}

We check that \(\rho_\psi(g)\rho_\psi(h)=\rho_\psi(gh)\). Use primes
on the entries of \(h\), and put
\(b=(gh)_{12}=\alpha\beta'+\beta\delta'\). Suppose first that
\(\beta\beta'b\ne0\). In the product kernel, the terms involving the
intermediate coordinate \(z\) have exponent
\[
 \frac{b}{2\beta\beta'}z^2-
 \left(\frac{x}{\beta}+\frac{y}{\beta'}\right)z .
\]
Completing the square gives the factor
\(\sqrt q\,\gamma_\psi\chi(b/(\beta\beta'))\). The exponent left over is
\[
 \frac{\delta x^2}{2\beta}+\frac{\alpha' y^2}{2\beta'}
 -\frac{\beta\beta'}{2b}\!
  \left(\frac{x}{\beta}+\frac{y}{\beta'}\right)^2
 =\frac{(gh)_{22}x^2-2xy+(gh)_{11}y^2}{2b},
\]
where the last equality uses \(\det g=\det h=1\).
Multiplying the three scalar factors gives
\(\chi(b)/(\sqrt q\,\gamma_\psi)\).

If \(\beta\beta'\ne0\) and \(b=0\), the sum over \(z\) vanishes
unless \(y=-\beta'x/\beta=x/(gh)_{11}\). There it contributes \(q\).
Using \((gh)_{11}=-\beta/\beta'\) and \(\gamma_\psi^2=\chi(-1)\),
the scalar becomes \(\chi((gh)_{11})\). Substitution of this \(y\)
in the remaining exponent gives \((gh)_{21}x^2/(2(gh)_{11})\).
If \(\beta=0\) the first kernel sets \(z=x/\alpha\), and if
\(\beta'=0\) the second sets \(z=\alpha'y\). Substitution in
\eqref{eq:field-kernel} gives the same multiplication law in these
cases. Thus the phases in a product of field operators can be read
from the product of the two-by-two matrices.

\section{Prescribing the row directions and signs}\label{app:prescribed}

The proof of Theorem~\ref{thm:index-eight} chooses the row directions
after the columns. If the four rows and their signs are prescribed,
Hasse's bound gives more information about the choice of columns.

Use \((u,1)\) for the point \(u\in K\) and \((1,0)\) for infinity.
Fix \(\alpha\notin\{0,1\}\) and take the rows in the order
\(\infty,0,1,\alpha\). For \((e,f,g)\in\{1,-1\}^3\), put
\[
 X_{e,f,g}=\{x\in K\setminus\{0,1,\alpha\}:
       (\chi(-x),\chi(1-x),\chi(\alpha-x))=(e,f,g)\}.
\]
Two columns in \(X_{e,f,g}\) and two in \(X_{e,-f,-g}\) suffice.
Indeed the infinity row has determinant \(1\) against every finite
column. The three other rows have signs \(e,f,g\) on the first pair
and \(e,-f,-g\) on the second. With row signs \(1,e,f,g\) and all
column signs positive, this is precisely \eqref{eq:eight-local}.
The two sets of columns are disjoint.

\begin{proposition}\label{prop:eight-large}
For every odd prime power \(q\ge35\) and every \(\alpha\notin\{0,1\}\),
each \(X_{e,f,g}\) contains at least two points.
\end{proposition}
\begin{proof}
Eight times the size of \(X_{e,f,g}\) is the sum over the allowed
points \(x\) of
\[
 (1+e\chi(-x))(1+f\chi(1-x))(1+g\chi(\alpha-x)).
\]
Sum first over the whole field. The constant term contributes \(q\),
and each of the three linear character sums is zero. By
\eqref{eq:quadratic-correlation}, each quadratic sum before its
choice of sign is \(-1\). Together the three contribute at least
\(-3\).

The remaining sum is, up to sign, the quadratic character sum of
\((-x)(1-x)(\alpha-x)\). This cubic has three distinct roots, so
the absolute value of its sum is at most \(2\sqrt q\). This is the
Hasse bound applied to the elliptic curve with affine equation
\(Y^2=(-X)(1-X)(\alpha-X)\) and one point at infinity
\cite[Theorem~7.3]{WeilBound}. Indeed the number of points, including
the point at infinity, is \(q+1+\sum_x\chi((-x)(1-x)(\alpha-x))\).
At each of \(0,1,\alpha\) one of the three factors
in the displayed product is one and the others are at most two.
Removing the three points costs at most twelve. Thus
\[
 |X_{e,f,g}|\ \ge\ \frac{q-15-2\sqrt q}{8}.
\]
This bound exceeds one for \(q\ge35\).
\end{proof}

\section{Explicit examples and the finite checks}\label{app:replay}

Table~\ref{tab:small-local} gives explicit choices in the coordinates
of Appendix~\ref{app:prescribed} for each odd field size from 9
through 34. For an extension field use the base-\(p\) digits of the
label as polynomial coefficients, constant term first. The moduli are
\(T^2+1\) over \(\F_3\) for \(q=9\), \(T^2+3\) over \(\F_5\) for
\(q=25\), and \(T^3+2T+1\) over \(\F_3\) for \(q=27\).
For instance, at \(q=9\) the label 4 means \(1+T\).
\begin{table}[htbp]
\centering
\begin{tabular}{r r c c c}
\hline
\(q\)&\(\alpha\)&\((e,f,g)\)&two in \(X_{e,f,g}\)&two in \(X_{e,-f,-g}\)\\
\hline
 9&2&\((-,+,-)\)&\(4,7\)&\(5,8\)\\
11&3&\((+,-,+)\)&\(2,10\)&\(7,8\)\\
13&2&\((+,-,+)\)&\(3,12\)&\(4,10\)\\
17&2&\((-,+,+)\)&\(3,10\)&\(7,12\)\\
19&2&\((+,+,-)\)&\(3,13\)&\(10,12\)\\
23&2&\((-,-,-)\)&\(3,4\)&\(12,16\)\\
25&2&\((+,+,+)\)&\(3,4\)&\(9,12\)\\
27&2&\((+,+,+)\)&\(3,4\)&\(10,14\)\\
29&2&\((-,-,+)\)&\(3,11\)&\(10,14\)\\
31&2&\((+,-,-)\)&\(3,6\)&\(13,23\)\\
\hline
\end{tabular}
\caption{Examples with row directions \(\infty,0,1,\alpha\). Signs in
the third column denote values of the quadratic character.}
\label{tab:small-local}
\end{table}

One can also start directly with the four squares at \(q=9\). Their
labels are \(1,2,3,6\). On these columns, rows \(4\) and \(8\) have
signs \((+,-,+,-)\) and \((-,+,-,+)\). Order the columns as
\(1,3,2,6\) and reverse the sign on row \(8\). Together with the
constant rows \(\infty,0\) this gives \eqref{eq:eight-local} in
the smallest field covered by Lemma~\ref{lem:four-squares}.

The \href{https://github.com/sashakolpakov/butson_towers}{Butson
Towers repository} contains the order-56 exponent table, the field
coordinates and the programs used to check them. To repeat the
calculations with Python 3.10 or later, check out the version used
here and run the
\href{https://github.com/sashakolpakov/butson_towers/blob/1b42adbc63a4162be951f5f4eb84203d863a0306/scripts/replay_index_eight.py}{verification script}.
\begin{verbatim}
git clone https://github.com/sashakolpakov/butson_towers.git
cd butson_towers
git checkout --detach 1b42adbc63a4162be951f5f4eb84203d863a0306
python3 scripts/replay_index_eight.py
\end{verbatim}
The program checks the printed directions and also finds a second
table in each field by starting from four nonzero squares as in
Lemma~\ref{lem:four-squares}. At
order 56 it constructs the exponent array, checks all 1,540 pairs
of rows and all 1,540 pairs of columns, and computes the two
row-triple counts of Proposition~\ref{prop:affine56-classes}.
This check uses only the Python standard library.

With NumPy and SymPy installed, running
\begin{verbatim}
python3 scripts/replay_index_eight.py --expanded
\end{verbatim}
also constructs the field-valued arrays from both sets of choices
and checks every row difference directly. The ten fields account for
149,776 unordered row pairs per construction, or 299,552 checks in
all. In an extension field the
program counts the differences as field elements before applying a
trace to the prime field.

\end{document}